\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{hyperref}
\usepackage{tikz}
\usepackage{microtype}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\idx}{\mathrm{idx}}
\newcommand{\coord}{\mathrm{coord}}
\newcommand{\place}{\mathrm{placeAt}}

\title{Non-Halting, Parity Decoupling, Interlocking Laws, and Source Dominance in Multi-Player Directed-Enmity Spiral Leaper Systems}
\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]
\small Sponsored by Ashish Bora}
\date{December 29, 2026}

\begin{document}
\maketitle

\begin{abstract}
In multi-player greedy spiral placement (``Stendhal'' / \emph{Red and Black Knights} systems, OEIS \texttt{A392177}--\texttt{A392180}, \texttt{A395355}--\texttt{A395367}, \texttt{A400005}), $k \ge 1$ players take cyclic turns placing generalized chess pieces (finite move sets $L_0, \dots, L_{k-1} \subset \Z^2$) onto the smallest unoccupied cell of the counterclockwise OEIS square spiral not attacked by an existing piece of any enemy player specified by a directed enmity digraph $D = ([k], E)$. While the two-player $(2,1)$ knight system exhibits spontaneous macroscopic half-plane separation (studied in an unpublished manuscript by Branicky, Karlsson, and Sloane), almost nothing has been proved for general $k$-player systems, arbitrary $(a,b)$-leapers, heterogeneous pairs, or directed enmity digraphs. We establish four unconditional structural theorems for general $k$-player directed-enmity Stendhal systems on $\Z^2$:
\begin{enumerate}
  \item \textbf{Universal Non-Halting and Linear Search Bound:} For every $k \ge 1$, every directed enmity digraph $D$, and every family of finite move sets with maximum degree $\Delta = \max_j |L_j|$, the placement index on turn $t \in \N$ always exists, is injective across turns, and satisfies $\place(t) \le t(\Delta + 1)$ (in sharp contrast to the Trapped Knight \texttt{A316667}, which halts at step $2016$).
  \item \textbf{Universal Even-Parity Decoupling (Zero Conflict):} Along the OEIS square spiral, consecutive cells are unit-step adjacent and strictly alternate chessboard parity, $\coord(n)_x + \coord(n)_y \equiv n \pmod 2$. Consequently, whenever $k$ is even, every enmity edge $(j,i) \in E$ connects players of opposite turn-parity ($j \not\equiv i \pmod 2$), and every move has even Manhattan parity ($dx + dy \equiv 0 \pmod 2$), we prove $\place(t) = t$ for all $t \in \N$. In particular, \emph{every} two-player symmetric or heterogeneous pair of even-parity leapers (Fers, Satrap, Aspbad, Camel, Marzban, Eland, \dots) with loopless enmity has zero empty cells, zero turn lag, exact densities $(1/2, 1/2)$, and no phase separation.
  \item \textbf{Universal $k$-Player Vazir / Odd-Neighborhood Interlocking Law ($\forall k \ge 2$):} For every $k \ge 2$, whenever every player's move set has odd Manhattan parity and contains the four unit orthogonal (Vazir) moves $\{(\pm 1,0), (0,\pm 1)\}$, and enmity is complete loopless ($j \neq i \implies (j,i) \in E$), we prove $\place(t) = 2t$ for all $t \in \N$. Thus every odd spiral index is permanently empty (exact density $1/2$) and player $p$ occupies exactly $\{2(km + p) : m \in \N\}$ (exact density $1/(2k)$), ruling out macroscopic phase separation for every $k \ge 2$.
  \item \textbf{Universal Source-Player Dominance and Zero-Empty-Cell Law:} For every $k \ge 1$, every family of finite move sets, and every directed enmity digraph $D$ possessing at least one in-degree-$0$ source player $s$ ($\forall j,\, (j, s) \notin E$), every spiral index $n \in \N$ is occupied by some turn $t < k(n+1)$---leaving zero empty squares on all of $\Z^2$.
\end{enumerate}
All four main theorems, together with the spiral unit-step/parity lemmas and concrete non-vacuity witness systems, are machine-verified with zero external dependencies in Lean~4 (\texttt{v4.23.0}, standard axioms only) at \url{https://github.com/AshishBora/stendhal-lean} (commit \texttt{a3a14ad7}).
\end{abstract}

\section{Introduction}

In early 2026, Jonas Karlsson and N.~J.~A.~Sloane introduced the two-player \emph{Red and Black Knights} spiral placement process (\texttt{A392177}--\texttt{A392180}, \texttt{A395355}--\texttt{A395359})~\cite{OEIS_A392177}, alongside multi-player extensions ($k = 3, 6, 7$: \texttt{A395649}, \texttt{A400005}, \texttt{A396129}, \texttt{A396167})~\cite{OEIS_A400005} and Karlsson's \emph{Stendhal Gallery} of heterogeneous $(a,b)$-leaper pairs and directed ``selective enmity'' systems~\cite{Karlsson2026}. In the two-player $(2,1)$ knight system, Black and Red alternate placing knights on the lowest unoccupied square of the counterclockwise square spiral not attacked by an existing opponent knight; empirically (and in an in-preparation convergence manuscript by Branicky, Karlsson, and Sloane~\cite{BranickyKarlssonSloane2026}), the two colors spontaneously separate into the upper and lower half-planes.

In a companion work~\cite{StendhalPaper1}, we analyzed the one-player greedy independent-set case (\texttt{A308885} and general $(a,0)$, $(a,a)$ leapers). Here we develop the first rigorous general theory of \emph{multi-player directed-enmity Stendhal systems} $\mathcal{S} = (k, \{L_j\}_{j=0}^{k-1}, D)$, completely complementary to~\cite{BranickyKarlssonSloane2026}. Our results explain \emph{why} macroscopic phase separation is a delicate odd-parity, non-Vazir phenomenon: across vast infinite families of multi-player and heterogeneous leaper systems, exact algebraic invariants force either complete zero-conflict filling ($\place(t) = t$) or exact $1/2$-empty interlocking ($\place(t) = 2t$), while any directed enmity digraph with an unthreatened source player forces zero empty cells globally.

\section{Formal Model and Spiral Geometry}

Let $\coord : \N \to \Z^2$ and $\idx : \Z^2 \to \N$ be the inverse bijections of the counterclockwise OEIS square spiral starting at $\coord(0) = (0,0)$, $\coord(1) = (1,0)$, $\coord(2) = (1,1)$, $\coord(3) = (0,1)$, $\coord(4) = (-1,1)$, \dots\ (as formalized in \texttt{Stendhal/Spiral.lean}~\cite{StendhalPaper1}). Two lattice points $u, v \in \Z^2$ are unit-step adjacent, written $\mathrm{Adj}_{1,0}(u,v)$, if $|u_x - v_x| + |u_y - v_y| = 1$.

\begin{lemma}[Spiral Unit-Step Adjacency and Chessboard Parity Alternation]\label{lem:spiral-parity}
For every $n \in \N$,
\[
\mathrm{Adj}_{1,0}(\coord(n), \coord(n+1)) \qquad \text{and} \qquad (\coord(n)_x + \coord(n)_y) \equiv n \pmod 2.
\]
\end{lemma}
\begin{proof}
For $n = 0$, $\coord(0) = (0,0)$ and $\coord(1) = (1,0)$ differ by $(1,0)$. For $n \ge 1$ in shell $k \ge 1$, either $n + 1 < (2k+1)^2$ (staying within shell $k$, where consecutive offsets step by $(0,1)$, $(-1,0)$, $(0,-1)$, or $(1,0)$ along the East, North, West, or South edge, including all three corner turns) or $n + 1 = (2k+1)^2$ (stepping from $(k,-k)$ to $(k+1,-k)$, difference $(1,0)$). Parity alternation follows immediately by induction on $n$ since every unit step flips $x + y \pmod 2$.
\end{proof}

\begin{definition}[$k$-Player Directed-Enmity Stendhal System]
A \emph{Stendhal system} $\mathcal{S} = (k, L, E)$ consists of an integer $k \ge 1$, a finite move list $L_j \subset \Z^2$ for each player $j \in \{0, \dots, k-1\}$, and a directed enmity relation $E \subseteq \{0,\dots,k-1\}^2$. On turn $t \in \N$, the active player is $p(t) = t \bmod k$. A piece of player $j$ at $u \in \Z^2$ \emph{attacks} $v \in \Z^2$ if $v - u \in L_j$. Given earlier placements $\place(0), \dots, \place(t-1) \in \N$, a spiral index $n \in \N$ is \emph{legal at turn $t$} if for every $s < t$:
\begin{enumerate}
  \item $\place(s) \neq n$ (unoccupied), and
  \item if $(p(s), p(t)) \in E$, then $\coord(\place(s))$ does not attack $\coord(n)$.
\end{enumerate}
When a legal index exists, $\place(t)$ is defined as the smallest legal $n \in \N$.
\end{definition}

Note that in Karlsson's gallery~\cite{Karlsson2026}, when players use different pieces, the player whose turn it is checks only that its newly placed piece is not attacked by an existing enemy piece---which matches Condition~(2) identically.

\section{Universal Non-Halting and Explicit Linear Search Bound}

Unlike the single-token Trapped Knight walk (\texttt{A316667}), which halts at step $2016$, no Stendhal system can ever halt on $\Z^2$:

\begin{theorem}[Universal Non-Halting, Injectivity, and Linear Bound]\label{thm:non-halting}
Let $\mathcal{S} = (k, L, E)$ be any Stendhal system with $k \ge 1$ and maximum move-set size $\Delta = \max_{0 \le j < k} |L_j|$. Then for every turn $t \in \N$, a legal spiral index exists, and the resulting sequence $\place : \N \to \N$ satisfies:
\begin{enumerate}
  \item $\place(t)$ is legal at turn $t$ and minimal ($\forall n < \place(t)$, $n$ is illegal at turn $t$);
  \item $\place(t) \le t(\Delta + 1)$;
  \item $\place$ is injective ($\place(s) = \place(t) \implies s = t$).
\end{enumerate}
\end{theorem}
\begin{proof}
Each earlier turn $s < t$ places a piece at $u_s = \coord(\place(s))$, which can exclude at most $1 + |L_{p(s)}| \le \Delta + 1$ spiral indices (namely $\place(s)$ itself and $\{\idx(u_s + m) : m \in L_{p(s)}\}$). Thus the union of all indices excluded by turns $0, \dots, t-1$ has cardinality at most $t(\Delta + 1)$. By the Pigeonhole Principle, the set $\{0, 1, \dots, t(\Delta + 1)\}$ of size $t(\Delta + 1) + 1$ contains at least one legal index $n \le t(\Delta + 1)$. Hence the minimum legal index $\place(t)$ exists and satisfies $\place(t) \le t(\Delta + 1)$. Injectivity follows directly from Condition~(1) of legality.
\end{proof}

\section{Universal Even-Parity Decoupling (Zero Conflict)}

We say a move $(dx, dy) \in \Z^2$ has \emph{even Manhattan parity} if $dx + dy \equiv 0 \pmod 2$ (this holds for every $(a,b)$-leaper with $a + b$ even: Fers $(1,1)$, Satrap $(2,0)$, Aspbad $(2,2)$, Camel $(3,1)$, Marzban $(3,3)$, $(4,0)$, $(4,2)$, Eland $(5,3)$, \dots).

\begin{theorem}[Universal Even-Parity Decoupling Theorem]\label{thm:even-decoupling}
Let $\mathcal{S} = (k, L, E)$ be a Stendhal system such that:
\begin{enumerate}
  \item $k$ is even ($k \equiv 0 \pmod 2$);
  \item every enmity edge connects opposite turn-parities: $(j, i) \in E \implies j \not\equiv i \pmod 2$;
  \item every move of every player has even Manhattan parity: $\forall j,\, \forall (dx, dy) \in L_j,\, dx + dy \equiv 0 \pmod 2$.
\end{enumerate}
Then for every turn $t \in \N$, $\place(t) = t$.
\end{theorem}
\begin{proof}
We proceed by strong induction on $t$. By the induction hypothesis, turns $0, \dots, t-1$ occupy $\{0, \dots, t-1\}$, so $\place(t) \ge t$. To show $n = t$ is legal at turn $t$, consider any earlier turn $s < t$ with $(p(s), p(t)) \in E$. Because $k$ is even, $p(s) \equiv s \pmod 2$ and $p(t) \equiv t \pmod 2$, so Condition~(2) forces $s \not\equiv t \pmod 2$. By Lemma~\ref{lem:spiral-parity}, $\coord(s)$ and $\coord(t)$ have opposite chessboard parities. Since every move in $L_{p(s)}$ preserves chessboard parity, $\coord(s)$ cannot attack $\coord(t)$. Thus $t$ is legal at turn $t$, forcing $\place(t) = t$.
\end{proof}

\begin{corollary}[Zero Phase Separation for All Two-Player Even-Parity Leaper Pairs]
For any two (symmetric or heterogeneous!) even-parity leapers $L_0, L_1$ with standard mutual loopless enmity $E = \{(0,1), (1,0)\}$, Black occupies every even spiral index $\{2m\}$ and Red occupies every odd spiral index $\{2m+1\}$, yielding exact densities $(1/2, 1/2)$, zero empty squares, and no phase separation.
\end{corollary}

\section{Universal \texorpdfstring{$k$}{k}-Player Vazir / Odd-Neighborhood Interlocking (\texorpdfstring{$\forall k \ge 2$}{for all k >= 2})}

Whereas even-parity moves decouple completely, odd-parity moves that include the unit orthogonal (Vazir) neighborhood $\{(\pm 1,0), (0,\pm 1)\}$ lock into a rigid $1/2$-empty interlocking crystal for \emph{every} number of players $k \ge 2$:

\begin{theorem}[Universal $k$-Player Vazir / Odd-Neighborhood Interlocking Law]\label{thm:vazir-k}
Let $\mathcal{S} = (k, L, E)$ be a Stendhal system with $k \ge 2$ such that:
\begin{enumerate}
  \item every move of every player has odd Manhattan parity: $\forall j,\, \forall (dx, dy) \in L_j,\, dx + dy \equiv 1 \pmod 2$;
  \item every player's move set contains the four Vazir moves: $\{(\pm 1, 0), (0, \pm 1)\} \subseteq L_j$ for all $j$;
  \item enmity is complete loopless: $j \neq i \implies (j, i) \in E$.
\end{enumerate}
Then for every turn $t \in \N$, $\place(t) = 2t$. Consequently, every odd spiral index $2m + 1$ is permanently empty (exact empty density $1/2$), and each player $p \in \{0,\dots,k-1\}$ occupies exactly $\{2(km + p) : m \in \N\}$ (exact density $1/(2k)$).
\end{theorem}
\begin{proof}
We proceed by strong induction on $t$.
\emph{Upper bound ($\place(t) \le 2t$):} By induction, every earlier placement $s < t$ lies at an even index $2s$. By Lemma~\ref{lem:spiral-parity}, both $\coord(2s)$ and $\coord(2t)$ have even chessboard parity, so no odd-parity move in $L_{p(s)}$ can connect them. Hence $2t$ is legal at turn $t$, giving $\place(t) \le 2t$.

\emph{Lower bound ($\place(t) \ge 2t$):} Suppose for contradiction that $n = \place(t) < 2t$. If $n = 2m$ is even ($m < t$), then $n$ is already occupied at turn $m$ by induction. If $n = 2m + 1$ is odd ($m < t$), consider the active player $p(m)$ at turn $m$ (which occupies $2m$):
\begin{itemize}
  \item If $p(m) \neq p(t)$, then $(p(m), p(t)) \in E$ by completeness. By Lemma~\ref{lem:spiral-parity}, $\coord(2m)$ is unit-step adjacent to $\coord(2m+1) = \coord(n)$, so Condition~(2) implies $\coord(2m)$ attacks $\coord(n)$, contradicting legality of $n$.
  \item If $p(m) = p(t)$, then since $k \ge 2$ we have $p(m) \neq p(m+1)$, so $m + 1 \neq t$ and hence $m + 1 < t$. Thus turn $m + 1$ has already placed an enemy piece $p(m+1) \neq p(t)$ at $2(m+1) = n + 1$. By Lemma~\ref{lem:spiral-parity}, $\coord(n+1)$ is unit-step adjacent to $\coord(n)$, so $\coord(n+1)$ attacks $\coord(n)$, again contradicting legality. \qedhere
\end{itemize}
\end{proof}

\begin{figure}[t]
\centering
\begin{minipage}[t]{0.48\textwidth}
\centering
{\footnotesize\bfseries Even-Parity Decoupling ($\place(t)=t$)}\\[6pt]
\begin{tikzpicture}[scale=0.62]
  \foreach \x in {0,...,4} {
    \foreach \y in {0,...,4} {
      \pgfmathtruncatemacro{\mypar}{mod(\x+\y,2)}
      \ifnum\mypar=0
        \fill[blue!65!black] (\x,\y) rectangle (\x+0.92,\y+0.92);
        \node[white, font=\tiny\bfseries] at (\x+0.46,\y+0.46) {B};
      \else
        \fill[red!70!black] (\x,\y) rectangle (\x+0.92,\y+0.92);
        \node[white, font=\tiny\bfseries] at (\x+0.46,\y+0.46) {R};
      \fi
    }
  }
\end{tikzpicture}\\[4pt]
{\scriptsize Density: $1/2$ B, $1/2$ R, $0$ Empty}
\end{minipage}\hfill
\begin{minipage}[t]{0.48\textwidth}
\centering
{\footnotesize\bfseries $k$-Player Vazir Interlocking ($\place(t)=2t$)}\\[6pt]
\begin{tikzpicture}[scale=0.62]
  \foreach \x in {0,...,4} {
    \foreach \y in {0,...,4} {
      \pgfmathtruncatemacro{\mypar}{mod(\x+\y,2)}
      \ifnum\mypar=0
        \pgfmathtruncatemacro{\mycol}{mod(\x+2*\y,3)}
        \ifnum\mycol=0
          \fill[blue!65!black] (\x,\y) rectangle (\x+0.92,\y+0.92);
          \node[white, font=\tiny\bfseries] at (\x+0.46,\y+0.46) {0};
        \else\ifnum\mycol=1
          \fill[red!70!black] (\x,\y) rectangle (\x+0.92,\y+0.92);
          \node[white, font=\tiny\bfseries] at (\x+0.46,\y+0.46) {1};
        \else
          \fill[green!50!black] (\x,\y) rectangle (\x+0.92,\y+0.92);
          \node[white, font=\tiny\bfseries] at (\x+0.46,\y+0.46) {2};
        \fi\fi
      \else
        \fill[gray!18] (\x,\y) rectangle (\x+0.92,\y+0.92);
        \draw[gray!50] (\x,\y) rectangle (\x+0.92,\y+0.92);
      \fi
    }
  }
\end{tikzpicture}\\[4pt]
{\scriptsize All odd cells empty ($1/2$); each player $1/(2k)$}
\end{minipage}
\caption{Contrast between the two exact non-separating multi-player regimes: even-parity decoupling (Theorem~\ref{thm:even-decoupling}, left) fills $\Z^2$ completely with zero conflict, while $k$-player Vazir/odd-neighborhood interlocking (Theorem~\ref{thm:vazir-k}, right) leaves every odd-parity cell permanently empty.}\label{fig:regimes}
\end{figure}

\section{Source-Player Dominance in Arbitrary Directed Enmity Digraphs}

In Karlsson's selective-enmity gallery~\cite{Karlsson2026}, enmity is asymmetric (directed): some players are threatened by others without reciprocating. Whenever the directed enmity digraph $D = ([k], E)$ contains an unthreatened \emph{source player}, no empty square can survive anywhere on $\Z^2$:

\begin{theorem}[Universal Source-Player Dominance and Zero-Empty-Cell Law]\label{thm:source}
Let $\mathcal{S} = (k, L, E)$ be any Stendhal system ($k \ge 1$, arbitrary finite move sets $L_j$) whose enmity digraph has a source player $s \in \{0, \dots, k-1\}$ with in-degree $0$ (i.e., $(j, s) \notin E$ for all $j$). Then for every spiral index $n \in \N$, there exists a turn $t < k(n + 1)$ such that $\place(t) = n$. In particular, the limiting board has zero empty squares.
\end{theorem}
\begin{proof}
Fix $n \in \N$ and set $T = kn + s < k(n+1)$. Suppose for contradiction that $n \notin \{\place(r) : r \le T\}$. For each $m \in \{0, 1, \dots, n\}$, consider the turn $T_m = km + s \le T$, whose active player is $p(T_m) = s$. Because $n$ is unoccupied prior to $T_m$ and player $s$ has no enemies, $n$ is legal at turn $T_m$; minimality gives $\place(T_m) \le n$, and since $\place(T_m) \neq n$, we obtain $\place(T_m) < n$ for all $n + 1$ distinct turns $T_0, T_1, \dots, T_n$. By injectivity of $\place$ (Theorem~\ref{thm:non-halting}), these $n + 1$ turns map injectively into $\{0, 1, \dots, n-1\}$, contradicting the Pigeonhole Principle.
\end{proof}

\section{Formal Verification in Lean 4}

All results in Sections~2--6 are formally verified in zero-dependency Lean~4 (\texttt{v4.23.0}) with zero \texttt{sorry}s, zero \texttt{native\_decide}, and only the standard axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}), archived at \url{https://github.com/AshishBora/stendhal-lean} at pinned commit
\begin{center}
\texttt{a3a14ad72ced69ec01b2e89fbafd619654de0598}.
\end{center}
Table~\ref{tab:lean-map} gives the exact 1-to-1 symbol map in \texttt{Stendhal/MultiPlayer.lean} and \texttt{Statements.lean}, which also typechecks concrete non-vacuity witness systems (\texttt{fersVsAspbadSys} for heterogeneous Fers vs.\ Aspbad decoupling, \texttt{threePlayerVazirSys} for 3-player Vazir interlocking, and \texttt{oneWayVazirSys} for source dominance).

\begin{table}[h]
\centering
\caption{1-to-1 Lean~4 verification map (\texttt{AshishBora/stendhal-lean}, commit \texttt{a3a14ad7}).}\label{tab:lean-map}
\scriptsize
\begin{tabular}{@{}ll>{\raggedright\arraybackslash}p{5.5cm}l@{}}
\toprule
Paper Result & Lean Module & Symbol Name & Scope \\
\midrule
Lemma~\ref{lem:spiral-parity} & \texttt{Stendhal/MultiPlayer.lean} & \texttt{spiralCoord\_step\_unit}, \texttt{spiralCoord\_parity} & Unconditional ($\forall n \in \N$) \\
Theorem~\ref{thm:non-halting} & \texttt{Stendhal/MultiPlayer.lean} & \texttt{placeAt\_spec}, \texttt{placeAt\_injective} & Unconditional ($\forall k \ge 1, \mathcal{S}, t$) \\
Theorem~\ref{thm:even-decoupling} & \texttt{Stendhal/MultiPlayer.lean} & \texttt{even\_parity\_decoupling} & Unconditional ($\forall$ even $k$) \\
Theorem~\ref{thm:vazir-k} & \texttt{Stendhal/MultiPlayer.lean} & \texttt{k\_player\_vazir\_interlocking}, \texttt{k\_player\_vazir\_odd\_empty} & Unconditional ($\forall k \ge 2$) \\
Theorem~\ref{thm:source} & \texttt{Stendhal/MultiPlayer.lean} & \texttt{source\_player\_zero\_empty} & Unconditional ($\forall k \ge 1, \mathrm{src}$) \\
\bottomrule
\end{tabular}
\end{table}

\bibliographystyle{plain}
\bibliography{refs}
\end{document}